\documentclass[10pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\R}{R}
\newcommand{\Ktwo}[1]{K_{2,#1}}

\title{Five Exact Ramsey Numbers for Pairs of Complete Bipartite Graphs}
\author{Ian D'Ambrosio\\\small Nth Research Collective
\and Thomas Vergeres\\\small Nth Research Collective}
\date{10 August 2026}

\begin{document}
\maketitle

\begin{abstract}
We record five ordinary two-colour Ramsey numbers for complete bipartite
graphs:
\[
\begin{split}
\R(\Ktwo{17},\Ktwo{17})&=66,\\
\R(\Ktwo{29},\Ktwo{30})&=116,\qquad
\R(\Ktwo{39},\Ktwo{40})=156,\\
\R(\Ktwo{43},\Ktwo{44})&=172,\qquad
\R(\Ktwo{47},\Ktwo{48})=188.
\end{split}
\]
The diagonal equality follows by combining the characterization of Exoo,
Harborth, and Mengersen with Gritsenko's strongly regular graph with
parameters $(65,32,15,16)$.  The other four follow from the theorem of
Lortz and Mengersen and symmetric Hadamard matrices of orders 116, 156, 172,
and 188 constructed in 2015--2018.  Consequently,
\[
\R(\Ktwo{n-1},\Ktwo n)=4n-4 \qquad (3\leq n\leq58).
\]
The April 2026 revision of the dynamic survey \emph{Small Ramsey Numbers}
records the diagonal interval as open and identifies these four asymmetric
cases as unresolved.  We include deterministic checks of all five finite
certificates.  The contribution is an explicit reconciliation of published
conditional Ramsey theorems with later published constructions; no new
strongly regular graph or Hadamard matrix is claimed.  The resulting exact
determinations close five entries in the maintained survey and complete its
stated almost-diagonal range through $n=58$.
\end{abstract}

\section{Introduction}

For graphs $G$ and $H$, let $\R(G,H)$ denote the least integer $N$ such that
every red-blue colouring of $E(K_N)$ contains a red copy of $G$ or a blue
copy of $H$.  Exact values are rare even when both forbidden graphs are
complete bipartite graphs with one part of size two.

The current revision of Radziszowski's dynamic survey records
\[
65\leq \R(\Ktwo{17},\Ktwo{17})\leq66
\]
as the first open diagonal case \cite{Radziszowski2026}.  The same survey
states that, for $3\leq n\leq58$, equality in
\[
\R(\Ktwo{n-1},\Ktwo n)\leq4n-4
\]
is unresolved only for $n=30,40,44,48$ \cite{Radziszowski2026,LortzMengersen2002}.
Later constructions of strongly regular graphs and Hadamard matrices close
all five gaps.

The relevant Ramsey theorems and finite constructions were published
separately, and their ordinary complete-host consequences appear not to have
been recorded.  We make the resulting exact values explicit and give
deterministic checks of each finite certificate.  The advance is the closure of
five named survey gaps and the resulting complete finite-range classification;
the mechanism is theorem--object reconciliation rather than a new general
Ramsey method, strongly regular graph, or Hadamard matrix.

\section{Known Ramsey results}

We use the following elementary reformulation throughout.

\begin{lemma}[Codegree criterion]\label{lem:codegree}
A graph contains a (not necessarily induced) copy of $\Ktwo t$ if and only if
some pair of distinct vertices has at least $t$ common neighbours.
\end{lemma}

\begin{proof}
The two vertices form the part of size two and any $t$ of their common
neighbours form the other part.  The converse is immediate from a copy of
$\Ktwo t$.
\end{proof}

Exoo, Harborth, and Mengersen proved the following characterization
\cite{ExooHarborthMengersen1991}:
\begin{equation}\label{eq:ehm}
\R(\Ktwo n,\Ktwo n)=4n-2
\quad\Longleftrightarrow\quad
\text{an }\operatorname{srg}(4n-3,2n-2,n-2,n-1)\text{ exists}.
\end{equation}
In particular, the general upper bound is $4n-2$.

Lortz and Mengersen proved the bound
\cite{LortzMengersen2002}:
\begin{equation}\label{eq:lm}
\R(\Ktwo{n-1},\Ktwo n)\leq4n-4\qquad(n\geq3),
\end{equation}
with equality whenever a symmetric Hadamard matrix of order $4n-4$ exists.
For completeness, Section~\ref{sec:asymmetric} includes the lower-bound
argument used for the four later matrices.

\section{The diagonal value}

\begin{theorem}\label{thm:diagonal}
$\R(\Ktwo{17},\Ktwo{17})=66$.
\end{theorem}

\begin{proof}
At $n=17$, the parameters on the right side of \eqref{eq:ehm} are
\[
(4n-3,2n-2,n-2,n-1)=(65,32,15,16).
\]
Gritsenko constructed a strongly regular graph with exactly these parameters
\cite{Gritsenko2021}.  Colour its edges red and its nonedges blue.  Every
pair has red codegree 15 or 16.  Its complement has parameters
\[
(65,65-32-1,65-2(32)+16-2,65-2(32)+15)=(65,32,15,16),
\]
so every pair also has blue codegree 15 or 16.  Lemma~\ref{lem:codegree}
therefore gives a colouring of $K_{65}$ with no monochromatic $\Ktwo{17}$,
and hence $\R(\Ktwo{17},\Ktwo{17})\geq66$.  The upper bound in
\eqref{eq:ehm} gives equality.
\end{proof}

Gritsenko prints a complete $65\times65$ adjacency matrix.  The ancillary
verifier reads that matrix directly and checks every parameter used below.

\section{Four asymmetric values}\label{sec:asymmetric}

\begin{lemma}\label{lem:hadamard}
If a symmetric Hadamard matrix of order $4n-4$ exists, then
\[
\R(\Ktwo{n-1},\Ktwo n)\geq4n-4.
\]
\end{lemma}

\begin{proof}
Let $H$ be such a matrix.  Negate $H$ if necessary and conjugate it by a
diagonal sign matrix so that its first row and column consist entirely of
$+1$ entries.  Delete that row and column to obtain a symmetric core $C$ of
order $4n-5$.  Every row of $C$ sums to $-1$, and two distinct rows have
inner product $-1$.

For two distinct rows, let $a,b,c,d$ count columns of types
$(+,+),(+,-),(-,+),(-,-)$, respectively.  The two row sums, the inner
product, and $a+b+c+d=4n-5$ give
\[
a=n-2,\qquad b=c=n-1,\qquad d=n-1.
\]
Colour the edge $ij$ of $K_{4n-5}$ positive or negative according to the
sign of $C_{ij}$.  Before excluding the endpoint coordinates $i$ and $j$,
any pair has $n-2$ common positive positions and $n-1$ common negative
positions.  Excluding the endpoints can only decrease these counts.  By
Lemma~\ref{lem:codegree}, the positive colour contains no $\Ktwo{n-1}$ and
the negative colour contains no $\Ktwo n$.  Thus $K_{4n-5}$ admits the
required avoiding colouring.
\end{proof}

Combining Lemma~\ref{lem:hadamard} with \eqref{eq:lm} yields equality.

\begin{theorem}\label{thm:four}
The following four equalities hold:
\[
\begin{array}{c@{\qquad}c}
\R(\Ktwo{29},\Ktwo{30})=116,&
\R(\Ktwo{39},\Ktwo{40})=156,\\[3pt]
\R(\Ktwo{43},\Ktwo{44})=172,&
\R(\Ktwo{47},\Ktwo{48})=188.
\end{array}
\]
\end{theorem}

\begin{proof}
Di Matteo, Djokovic, and Kotsireas constructed symmetric Hadamard matrices
of orders 116 and 172 \cite{DiMatteoDjokovicKotsireas2015}.  Balonin et al.\
constructed one of order 156 \cite{BaloninEtAl2017}, and Balonin, Djokovic,
and Karbovskiy constructed one of order 188 \cite{BaloninDjokovicKarbovskiy2018}.
These orders are $4n-4$ for $n=30,40,44,48$, respectively.  Apply
Lemma~\ref{lem:hadamard} and the upper bound \eqref{eq:lm}.
\end{proof}

\begin{corollary}\label{cor:range}
For every integer $n$ with $3\leq n\leq58$,
\[
\R(\Ktwo{n-1},\Ktwo n)=4n-4.
\]
\end{corollary}

\begin{proof}
The April 2026 survey states that equality in this range was known except
for exactly $n=30,40,44,48$
\cite{LortzMengersen2002,Radziszowski2026}.  Theorem~\ref{thm:four} settles
those four remaining cases.
\end{proof}

\section{Independent finite verification}\label{sec:verification}

The accompanying Python verifier uses only the standard library.  For the
diagonal case it reads the 65 rows printed by Gritsenko and checks the zero
diagonal, symmetry, degree 32, and every red and blue pair-codegree.  For the
four asymmetric cases it reconstructs the propus arrays from the published
difference families, verifies all entries, symmetry, and every Hadamard row
inner product, normalizes each matrix, and checks every pair-codegree in the
derived colouring.

\begin{table}[ht]
\centering
\caption{Deterministic certificate output.  The final two columns give the
maximum common-neighbour count in the two colours.}
\label{tab:certificates}
\begin{tabular}{@{}lrrr@{}}
\toprule
Claim & Witness vertices & First colour & Second colour\\
\midrule
$\R(\Ktwo{17},\Ktwo{17})=66$ & 65  & 16 & 16\\
$\R(\Ktwo{29},\Ktwo{30})=116$ & 115 & 28 & 29\\
$\R(\Ktwo{39},\Ktwo{40})=156$ & 155 & 38 & 39\\
$\R(\Ktwo{43},\Ktwo{44})=172$ & 171 & 42 & 43\\
$\R(\Ktwo{47},\Ktwo{48})=188$ & 187 & 46 & 47\\
\bottomrule
\end{tabular}
\end{table}

The verification files accompanying this article may be checked by running
\begin{verbatim}
python3 -m loop.complete_bipartite_ramsey
python3 -m unittest tests.test_hadamard_ramsey
\end{verbatim}
The verifier, tests, and input certificates are included as ancillary files.
The certificate SHA-256 digests are
\begin{verbatim}
6015bce8548584f108e6b5c51365bd6ae7c46349176f1b0fc87924ec0377df81
  gritsenko-srg65.rows
eef979c2bc99cdd299b963f7af6ba62e169b43b1aa6115cba0488c149d9f1e22
  k2n-ramsey-hadamard.json
\end{verbatim}

\section{Relation to prior work}

The five equalities are consequences of published theorems and published
finite constructions.  The contribution here is to draw these consequences,
record the finite-range corollary, and provide independently checkable
certificates.  The specialist survey revised on 24 April 2026 records all five
positions as unresolved \cite{Radziszowski2026}.

The derivations are short once the correct sources are placed together, but
their consequences change the accepted tabulated record: five stated open
intervals become exact values, the first open diagonal case is settled, and
the survey's entire almost-diagonal range through $n=58$ becomes complete.
Proof length and record significance are distinct.

As of 10 August 2026, we found no earlier public source stating any of the five
equalities.  We searched exact and alternative notation, theorem classes,
graph parameters, construction orders, forward citations of the construction
papers, and the full text of closely related work.  General ordinary
complete-bipartite bounds and asymptotics do not state these finite conclusions
\cite{LortzMengersenBounds2002,LortzMengersen2003,MishraPal2013,LiuDu2025}.
The closest Hadamard and strongly-regular-graph syntheses concern multipartite
host invariants rather than ordinary Ramsey numbers
\cite{PerondiMonteCarmelo2019,AnuwiksaEtAl2023}.  The ancillary search log
records the queries and scope.  This search cannot exclude an unindexed or
unpublished observation.

\paragraph{Data and code availability.}
The arXiv ancillary files contain the certificates, deterministic verifier,
tests, search log, and SHA-256 manifest.  Mathematical verification requires
only the Python standard library.

\paragraph{Author contributions and discovery history.}
Thomas Vergeres developed the Concorde Research System, through which the
diagonal consequence was first surfaced.  Ian D'Ambrosio led the subsequent
Beyond-assisted reconciliation that surfaced the four almost-diagonal
consequences and prepared the verifier, prior-art audit, and manuscript.  The
authors thank the authors and maintainers of the cited surveys, construction
papers, and graph databases.

\paragraph{Research-system disclosure.}
This research was conducted by Ian D'Ambrosio and Thomas Vergeres with
assistance from the Concorde and Beyond Research Systems.  Beyond, operated by
Nth Research Collective, supported literature retrieval, theorem--object
matching, certificate reconstruction, code and test development,
orchestration, adversarial review, and drafting.  The human authors made the
final scientific judgments and accept responsibility for the accuracy,
integrity, originality, and conclusions.  Research systems are not authors.

\begingroup
\footnotesize
\bibliographystyle{plain}
\bibliography{references}
\endgroup

\end{document}